\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=0.95in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{amsmath,amssymb}
\DeclareUnicodeCharacter{2265}{\ensuremath{\geq}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\leq}}
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{03A3}{\ensuremath{\Sigma}}
\DeclareUnicodeCharacter{03B1}{\ensuremath{\alpha}}
\DeclareUnicodeCharacter{0394}{\ensuremath{\Delta}}
\DeclareUnicodeCharacter{03B4}{\ensuremath{\delta}}
\DeclareUnicodeCharacter{222A}{\ensuremath{\cup}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={A proof of Notik's separated-subset-sums conjecture},
  pdfauthor={David H. Millner},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{A proof of Notik's separated-subset-sums conjecture}
\author{David H. Millner}
\date{17 December 2026}

\begin{document}
\maketitle

\begin{abstract}
For each integer $n\geq6$, let
$H_n=\sum_{j=0}^{n-1}\binom{j}{\lfloor j/2\rfloor}$.
We prove that any $n$ positive real weights whose subset sums are pairwise
at least one apart have largest weight at least $H_n+1$, as conjectured by
Esther Notik. Malek's threshold-rounding theorem reduces this claim to
excluding a set of positive integer weights with distinct subset sums and
maximum $H_n$. At the equality threshold, Harper's isoperimetric inequality
imposes membership restrictions at four ranks. These restrictions force
two distinct subsets to have the same sum.
\end{abstract}

\textbf{Theorem 1.} For every integer \(n\geq6\), if \(a_1,\ldots,a_n\)
are positive real weights with pairwise unit-separated subset sums, then
\[
\max_{1\leq i\leq n}a_i
\;\geq\; H_n+1,\qquad
H_n=\sum_{i=0}^{n-1}\binom{i}{\lfloor i/2\rfloor}.
\] This is the conjecture in Notik {[}1, §7, item 4{]}. Malek's
threshold-rounding theorem {[}4, Theorem 1{]} reduces any counterexample
to positive integer weights with distinct subset sums and maximum
\(M=H_n\). We exclude these integer weights below. The rounded weights
are positive because unit separation implies \(a_i\geq1\) for every
\(i\). We use the finite Hamming-cube vertex-isoperimetric theorem of
Harper {[}2{]}; see also {[}7, Theorem 1{]} for the simplicial-order
formulation. The bandwidth normalization follows {[}3, Theorem 2.1{]},
and the integer subset-sum ordering is the one in {[}3, Proposition
2.2{]}.

\subsection{1. Harper equality and coordinate
counts}\label{harper-equality-and-coordinate-counts}

Write \(N=2^n\) and \(D=N/2\), and denote the sorted subset sums,
indexed from one, by \(v_t\). Let \(G,F\) be the minimum
closed-neighborhood sizes at each rank in the n and n−1 cubes, given by
Harper's simplicial order (weight, then lexicographic on increasing
index lists; equivalently weight, then descending binary masks). A cut t
with G(t)=t+M is saturated: the neighborhood of its first t subsets is
contained among the sums at most v\_t+M, of which there are at most t+M.
Thus its neighborhood is exactly the first t+M subsets, and every
integer between v\_t and v\_\{t+M\} occurs.

Fix a weight w and let p(t) and q(t)=t−p(t) be the counts of labels
omitting and containing w in the first t subsets. These are
nondecreasing 1-Lipschitz functions of integer t; p≥q by removing w. The
two closed-neighborhood sections have sizes at least F(p), max(p,F(q));
the split into nested Harper initial segments of the two cardinalities
attains this sum, so it is at least G(t). At a saturated cut, both
equalities p(t+M)=F(p(t)), q(t+M)=max(p(t),F(q(t))) hold. For thresholds
L and L+w, the containing-w count at L+w equals the omitting-w count at
L, by deletion of w. In §2 we identify exactly when these numerical
thresholds correspond to the relevant rank cuts. Complement gives
p(N−t)=D−q(t), q(N−t)=D−p(t). For the Harper profile itself,
H(u)=max\{x:F(x)≤u\}=D−F(D−u): an initial segment of size x has no edge
to or intersection with the final segment of size D−u iff its closed
neighborhood has size ≤u. Reverse that condition, complement and use the
fact that complement reverses the order.

\subsection{2. The fixed cuts and local Harper
data}\label{the-fixed-cuts-and-local-harper-data}

Let \(r\) be the one-based rank of the word formed by repeating \(10\)
exactly \(\lfloor(n-1)/2\rfloor\) times, appending a \(0\), and also
prepending a \(0\) if \(n\) is even. Put J=\{0,1,3,4,10,11,13,14\},
b=N−M−r. All r+j for j∈J and b+1−j for j∈J are saturated. Also
G(r−1)=r+M−2. Here is the verification and lifting:

\begin{itemize}
\tightlist
\item
  For a word ending 0, its initial-segment closed neighborhood ends at
  the word with the last bit changed to 1. In the next layer the first
  predecessor of a word is obtained by deleting its last 1. When the
  input ends in 0, the latest next-layer extension of it appends a 1 in
  the final position. Lower layers including the entire input layer are
  already in the neighborhood (our input layer is nonzero).
\item
  When a bit \(\alpha\) is prepended to a word \(u\) to produce a word
  of length \(d\), the rank increases by
  \(\sum_{i<|\alpha u|}\binom{d-1}{i}\), where \(|\alpha u|\) is the
  Hamming weight. This follows by counting masks of lower weight and the
  two blocks at the same weight. In the chosen alternating words the new
  weight is floor((d−1)/2); the gap between the input and its extension
  therefore increases by the central coefficient
  \(\binom{d-1}{\lfloor(d-1)/2\rfloor}\), which is exactly the increment
  of M. The eight words at these offsets have the same weight and end 0
  in the base lengths 10 and 11. Prepending preserves their rank
  differences because at fixed weight a fixed-prefix block is
  contiguous. Thus they remain saturated in all higher dimensions. For
  \(G(r-1)\), the increment \(G(r)-G(r-1)\) is \(2\) since the word at
  rank \(r\) ends in \(100\): in a nonzero layer the derivative at a
  word is the number of coordinates after its last 1. Indeed these are
  the extensions for which it is the lex-first predecessor.
\item
  The complement of the extended word reverses order and again ends 0.
  Its extension is the complement of the original word, yielding the
  reflected critical cuts. This works also for the directly checked
  dimensions 6--9, since all eight words end 0.
\item
  In each base dimension \(n=6,\ldots,11\), direct enumeration gives the
  increment vector \(G(r+j)-G(r+j-1)\) for \(j=0,\ldots,14\):
  \[(2,1,0,2,1,0,1,0,0,3,2,1,0,2,1).\] Together with \(G(r)=r+M\), its
  partial sums check every offset in \(J\) and give \(G(r-1)=r+M-2\).
\item
  Let Δ=b+1−r. It is at least 14 and at most M. Using the rank
  recurrence above, the increment of Δ from n to n+1 is zero for n even
  and the increment of M for n odd. The base Δ\_6 is 14. Thus the
  intervals {[}r,r+M{]} and {[}b+1,b+1+M{]} overlap, and there is a
  single constant C with v\_t=C+t throughout that union. For every
  integer t from r−1 through b+1+M, the numerical threshold C+t includes
  exactly the first t labels. At t=r−1 this follows from integer spacing
  and v\_r=C+r; it does not assert v\_(r−1)=C+r−1. Whenever both t and
  t+w belong to this range, the threshold identity from §1 gives
  q(t+w)=p(t). In §4 the needed cuts are r+j, r+M+j and r+j+δ, where
  −1≤j≤14 and 0≤δ≤M−1, so every translation used is within range.
\end{itemize}

Let P,Q be the section sizes of the \emph{Harper} prefix of rank r,
split on its last bit. The last member of the first section is the
alternating word without its trailing zero, and the last member of the
second, one weight layer lower, is the preceding eligible mask, ending
\ldots110000 (replacing the suffix \ldots101010). For n≥10, both
statements follow by comparing the binary masks before appending the
last bit. For large dimensions their nine-bit suffixes are 010101010 and
010110000; the earlier bits are fixed. For n≥10 the extension of the
second section mask is two positions before the first section mask (the
intervening mask ends \ldots101100), so F(Q)=P−2. The extension of the
full rank-r word has exactly P masks in the containing section, so
F(P)+P=r+M. For n=6--9 these identities and all needed section data are
computed directly; no suffix formula is assumed there.

Write A(x)=F(P+x)−F(P), B(x)=F(Q+x)−F(Q). Their required windows, with
arguments in increasing order, are:

\begin{itemize}
\tightlist
\item
  \(A(-3),\ldots,A(14)\): -3,-3,-1,0,0,1,1,1,3,4,4,5,5,5,6,6,6,6.
\item
  \(B(-1),\ldots,B(12)\): -4,0,3,5,6,6,9,11,12,12,14,15,15,16.
\end{itemize}

To see uniformity, the rank windows at the two nine-bit masks (ranks 207
and 81 in the nine-cube) lie wholly in their respective suffix weight
layers, as verified in the base calculation. Thus each window lies in a
fixed-prefix block at larger dimensions, and each word retains its own
number of trailing zeros. The derivative counts just proved remain
unchanged. The small lengths n=6--9 use direct exact checks of their two
windows. Here are the base ranks and profile values; they can be
obtained by counting the two section prefixes in simplicial order and
applying the derivative rule above.

\begin{longtable}[]{@{}rrrrrrrr@{}}
\toprule\noalign{}
n & M & r & Δ & P & Q & F(P) & F(Q) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
6 & 23 & 14 & 14 & 12 & 2 & 25 & 10 \\
7 & 43 & 36 & 14 & 28 & 8 & 51 & 26 \\
8 & 78 & 65 & 49 & 50 & 15 & 93 & 48 \\
9 & 148 & 158 & 49 & 114 & 44 & 192 & 112 \\
10 & 274 & 288 & 175 & 207 & 81 & 355 & 205 \\
11 & 526 & 674 & 175 & 463 & 211 & 737 & 461 \\
\end{longtable}

\subsection{3. Large slack: restrictions on the membership
bits}\label{large-slack-restrictions-on-the-membership-bits}

Let p=p(r), q=q(r), and set d=min(F(p)−q,F(q)−p). Suppose d≥6. Rename
the two sizes X,Y with X the one incremented at r+1. Write
h\_i=F(X+i)−F(X+i−1) and k\_i=F(Y+i)−F(Y+i−1). For arbitrary section
sizes A,B the attainable minimum closed-neighborhood size is
max(B,F(A))+max(A,F(B)), by taking nested Harper sections. The slack
assumption implies 1≤X,Y≤D−6: each profile is at most D and neither
section can be empty since F(0)=0. Thus the perturbations below have
valid section sizes. Both sections are active (the F values exceed the
opposite size) at r and r+1, so h\_1=1. The lex derivative rule gives
h\_2=0: a word ending 10 is followed by the same prefix ending 01.
Comparison with the candidate split X+3,Y at the saturated cut r+3
forces h\_3≥2. The preceding word for h\_1=1 either ends 100 (so
h\_0=2), or the h\_1 word ends 110, followed by endings 101 and 011,
contradicting h\_3≥2. Thus h\_0=2.

At r+3 the candidate X+2,Y+1 forces k\_1≥2. At r−1 the split X,Y−1 has
bound at most the saturated value at r less min(k\_0,d). Since
G(r−1)=r+M−2, k\_0≤2. If k\_1=2, its word ends 100; the predecessor has
derivative 3 unless the word ends 1100, in which case k\_0=0 and the
next endings are 1010,1001,0110. Therefore k\_1 through k\_4 are
2,1,0,1. The split X−1,Y+4 would have both F terms still maximal,
possibly with equality (the worst slack loss is h\_0+4=6) and
neighborhood size r+M−2+4\textless r+M+3, impossible. Hence k\_1≥3.
Since k\_0≤2, it follows that k\_0=0: a lex successor to a word with
positive trailing-zero count reduces that count by exactly one. This
rules out any Y increments between r and r+3: if Y is incremented once,
the increase is at least k\_1+h\_1+h\_2≥4; if twice, it is at least
k\_1+h\_1≥4; if three times, a split must first have incremented X at
r+1. Between r+3 and r+4 it is also impossible, as the allowable
neighborhood increment there is 1. The membership bits at r+1 and r+4
thus coincide. These arguments use actual monotone section sizes at the
cuts and arbitrary candidate splits only for Harper lower-bound
comparisons.

At b=N−(r+M), the mirrored section sizes are D−F(X), D−F(Y), with their
original absent/present roles swapped. Their derivatives are
respectively 1 and ≥2. In fact F(D−F(X))=D−X because h\_1\textgreater0,
while F(D−F(X)+1)=D−X+1 because h\_0\textgreater0, by the
inverse-profile identity. For Y the same calculation with
k\_1\textgreater0 and k\_0=0 gives an increase of at least 2. The two
reflected sections at b are active with slack ≥6 (their closed sizes are
D−X,D−Y in the swapped roles); they stay active at b+1. At b the total
closed size is b+M by these inverse relations, and the actual
neighborhood has size at most b+M by consecutiveness. The cut b+1 is
saturated, so only the complement of the X section can increment in this
step. The bit at b+1 is opposite to the one at r+1. No condition on the
third marked bit is needed in this case.

\subsection{4. Small slack: a dimension-independent
certificate}\label{small-slack-a-dimension-independent-certificate}

If d≤5, then at r the identity p+F(p)=r+M−max(0,d) gives P−2≤p≤P, since
the strictly increasing p+F(p) drops by 2,5,6 at the first three
decrement steps. Write δ=M−w. At r+j define x=p(r+j)−P, u=p(r+j+δ)−P,
y=j−u. The translated coordinate equation means that q(r+M+j)=P+u and
p(r+M+j)=F(P)+y. At r, saturation gives u=max(x,B(−x)−2)≤3. At r+10 the
local table applied to the saturated split forces x≥4: of x=−2,\ldots,10
only 4,5,6 satisfy A(x)+max(x,B(10−x)−2)=10. Monotonicity then rules out
δ≥10.

For the rest of the small-slack proof, put x\_j=p(r+j)−P and
u\_j=x\_\{j+δ\}. At each indicated row j use only the monotonicity
bounds −2+min(j,0)≤x\_j≤max(j,0), x\_j≤u\_j≤x\_j+9, and x\_j≥4 if j≥10,
as well as the neighborhood-containment inequalities
\texttt{max(x\_j,B(j−x\_j)−2)\ ≤\ u\_j\ ≤\ j−A(x\_j)}. The containment
is valid also at nonsaturated cuts: any neighbor has sum at most the cut
value plus M. Both cuts used in applying the translation identity lie in
the consecutive interval from §2. Direct substitution gives:

\begin{longtable}[]{@{}rl@{}}
\toprule\noalign{}
j & Possible pairs (x\_j,u\_j) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
−1 & (−2,1), (−2,2), (−1,−1), (−1,0) \\
0 & (−2,3), (−1,1), (0,0) \\
1 & (−2,4), (0,1), (1,1) \\
2 & (−2,4), (−2,5), (1,1), (1,2) \\
3 & (−1,4), (1,3), (2,2) \\
4 & (0,4), (1,4), (2,3), (3,3) \\
\end{longtable}

The rows from 9 to 12 are exactly those from −1 to 2 with 6 added to
both entries. In particular x\_9≥4. The four membership bits in order
(r+1,r+4,r+11,b+1) are
\texttt{(1+x\_0−x\_1,\ 1+x\_3−x\_4,\ 1+x\_10−x\_11,\ 1+u\_−1−u\_0)}. For
the fourth use p(b+j)=D−p(r+δ−j) for j=0,1, from complement and
translation. Only three cases at j=0 remain.

\begin{itemize}
\tightlist
\item
  \textbf{(x\_0,u\_0)=(0,0).} Rows 1 and 2 give x\_2=1 so δ≤1. If δ=0,
  x\_1=1, x\_3=2, x\_4=3, u\_−1=−1 from the diagonal pairs. If δ=1,
  x\_1=0 and u\_−1=x\_0=0. Here x\_3=2, since if x\_3=1, the table gives
  u\_3=3 but u\_2=x\_3=1, violating the unit increase bound. Hence
  u\_3=x\_4=2. The identical rule at the translated rows 10--12 gives
  x\_11−x\_10=1 when δ=0 and 0 when δ=1: at these δ, the other two types
  are impossible by the row 11--12 comparisons used below. The masks are
  0000 and 1111.
\item
  \textbf{(x\_0,u\_0)=(−1,1).} Rows 1 and 2 give (x\_1,u\_1)=(0,1) and
  x\_2=1, so δ≥2. Then x\_3=1 by monotonicity and x\_\{δ+1\}=1; hence
  u\_3=3. Since x\_9≥4, δ+3\textless9, giving δ≤5. The unit increase
  bound implies u\_2=2 (row 2 gives u\_2≤2). Thus x\_4=2 if δ=2; if δ≥3
  it equals 1 by monotonicity and x\_\{δ+1\}=1. Also u\_−1=0 if δ=2 and
  1 if δ=3--5. At rows 10--12 the first type requires δ≤1 and the third
  requires δ≥7; thus x\_11−x\_10=1. The masks are 0000 at δ=2 and 0101
  at δ=3--5.
\item
  \textbf{(x\_0,u\_0)=(−2,3).} Rows 1 and 2 force x\_1=x\_2=−2; reaching
  x\_δ=3 takes at least five more ranks so δ≥7. Also δ≤8 since x\_9≥4.
  Rows 3 and 4 give x\_3=−1, x\_4=0, u\_4=4. As δ+4≥11, x\_11≤u\_4=4;
  the high rows force x\_10=x\_11=4. By x\_δ=3 and the unit increase
  bound, u\_−1≥2, and row −1 forces u\_−1=2. The mask is 1010.
\end{itemize}

For the exclusion of the first and third types at j=10, the relative
inequalities δ≤1 and δ≥7 use only the first three rows of each type, so
they translate directly. This proves the claimed mask classification by
a fixed table and adjacent inequalities, without search.

\subsection{5. Forced collision}\label{forced-collision}

For each four-bit mask C write W(C) for the total weight of its
coordinates. Large slack permits only 1100,1110,0001,0011. In small
slack, 0000 requires weight M or M−2, 1111 requires M−1, 1010 requires
M−8 or M−7, and 0101 requires M−5,M−4 or M−3. No other patterns occur.

The first and fourth marked sums add to the total weight minus
\((M-1)\), by complement and their ranks summing to N+2−M. Therefore
W(0000)−W(1111)=M−1, forcing all three of M−2,M−1,M. The rank difference
to the second gives W(0101)−W(1010)=3. Let \(c_+\) and \(c_-\) count the
coordinates with masks \(0101\) and \(1010\). If \(c_+>c_-\), pair each
negative term with a positive term: every positive weight exceeds every
negative weight, and an unpaired positive term is at least \(M-5>3\). If
\(c_+<c_-\), either there is no positive term, or one positive and two
negative terms give difference at most \((M-3)-(M-8)-(M-7)=12-M<0\). If
both counts are two, the difference is at least
\((M-5)+(M-4)-(M-8)-(M-7)=6\). Thus there is exactly one term of each
sign, with weights \(a\) and \(a+3\), where \(a=M-8\) or \(M-7\). The
rank difference to the third gives W(0011)−W(1100)=10. Now let I(C)
denote the set of coordinates with mask C. The following table gives the
two subsets explicitly, with a weight denoting its unique coordinate.

\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
Case & First subset & Second subset \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
a=M−8 & I(0011) ∪ \{M−8, M−5\} & I(1100) ∪ \{M−2, M−1\} \\
a=M−7 & I(0011) ∪ \{M−7, M−4\} & I(1100) ∪ \{M−1, M\} \\
\end{longtable}

In each row, a+(a+3)+10 equals the sum of the two displayed weights in
the right-hand subset. Since W(0011)−W(1100)=10, the displayed subsets
have equal sums. They are nonempty and disjoint, as the coordinates have
different masks. This contradiction excludes M in every dimension n≥6.

\subsection{Attribution and scope}\label{attribution-and-scope}

The real-to-integer threshold reduction and the critical alternating
rank come from Malek {[}4{]}. The conjecture was already known for
dimensions six through eight {[}1, §7{]}. Malek {[}6{]} treats dimension
nine; Schubr {[}5, Theorem 2{]} gives a stronger bound in dimension
nine. Schubr also reproves the rounding step and treats the
critical-rank lift and overlap {[}5, Theorem 1 and §2{]}. His Appendix A
uses coordinate sections and the trailing-zero derivative at critical
cuts in dimension nine. The contribution here is the uniform membership
restriction at four marked ranks and the consequent collision, which
excludes equality at the integer threshold in every dimension
\(n\geq6\). No claim about the exact real or integer optima, larger
uniform gaps, or universal priority is made.

\subsection{Computational checks and AI
assistance}\label{computational-checks-and-ai-assistance}

The proof is presented mathematically. An auxiliary Lean 4.19.0 replay
checks selected finite rank tables, symbolic rank recurrences, a finite
small-slack four-mark implication, and the final integer collision
conditional on its stated membership hypotheses. The finite computations
using \texttt{native\_decide} depend on \texttt{Lean.ofReduceBool}; the
symbolic collision lemma does not. The replay does not formalize
Harper's theorem, Malek's reduction, or the whole manuscript.

OpenAI ChatGPT models were used to explore proof strategies, develop and
draft arguments, cross-check literature, create scripts and Lean checks,
and provide independent model reviews. These checks are not human peer
review. Responsibility for the submission and its claims rests with the
author.

\subsection{References}\label{references}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Esther Notik, \emph{Positive dual certificates for real separated
  subset sums: Chamber optimality of the Conway--Guy and Bohman sets,
  and exact values up to eight},
  \href{https://arxiv.org/abs/2611.17360v1}{arXiv:2611.17360v1}, §7 item
  4.
\item
  L. H. Harper, \emph{Optimal numberings and isoperimetric problems on
  graphs}, J. Combinatorial Theory \textbf{1} (1966), 385--393,
  \href{https://doi.org/10.1016/S0021-9800(66)80059-5}{doi:10.1016/S0021-9800(66)80059-5}.
\item
  Simone Costa and Stefano Della Fiore, \emph{A bandwidth refinement of
  the Erdős distinct subset sums bound},
  \href{https://arxiv.org/abs/2609.27941v1}{arXiv:2609.27941v1},
  Proposition 2.2.
\item
  Aafi Khan Malek, \emph{Rounding separated subset sums at the
  hypercube-bandwidth threshold},
  \href{https://raw.githubusercontent.com/Aafimalek/novel-discoveries/785f76b1/nine-separated-subset-sums/verification/uniform-harper-threshold/bandwidth-threshold-rounding.tex}{28
  November 2026 source, §2 and Theorem 1}.
\item
  Scott Schubr, \emph{Real and integer separated subset sums at the
  Harper bound},
  \href{https://research.luminaryoddities.org/real-and-integer-separated-subset-sums-at-the-harper-bound/v/2}{edition
  2}, 3 December 2026, Theorems 1--2, §2 and Appendix A,
  \href{https://doi.org/10.5281/zenodo.24803361}{doi:10.5281/zenodo.24803361}.
\item
  Aafi Khan Malek, \emph{A lower bound of 149 for nine separated subset
  sums}, \href{https://hexagonmath.org/2612.00485v1}{Hexagon
  2612.00485v1}, Theorem 1.
\item
  Eero Räty, \emph{Uniqueness in Harper's vertex-isoperimetric theorem},
  \href{https://arxiv.org/abs/1806.11061v2}{arXiv:1806.11061v2}, Theorem
  1.
\end{enumerate}

\end{document}